\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,hmargin=27mm,vmargin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{booktabs,tabularx}
\usepackage[unicode,hidelinks]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdftitle={Single-Execution Tight Fully Dynamic Group Signatures and Accountable Ring Signatures from Plain LWE},
  pdfauthor={Peiwei Wu, Qian Peng},
  pdfsubject={Security reductions for signatures in the honest common reference string model},
  pdflinkmargin=0.25pt,
  linkbordercolor={0 0 0},citebordercolor={0 0 0},urlbordercolor={0 0 0},
  pdfdisplaydoctitle=true
}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{ceilingleftBig}{2308}
  \pdfglyphtounicode{ceilingrightBig}{2309}
  \pdfglyphtounicode{radicalbig}{221A}
  \pdfglyphtounicode{radicalBigg}{221A}
  \pdfglyphtounicode{logicalordisplay}{22C1}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{mapsto}{007C}
\fi
\ifdefined\XeTeXversion
  \newwrite\unicodefile
  \newcommand{\mathcmap}[3]{%
    \immediate\openout\unicodefile=\jobname-#1.cmap
    \immediate\write\unicodefile{\csname @percentchar\endcsname!PS-Adobe-3.0 Resource-CMap}%
    \immediate\write\unicodefile{/CIDInit /ProcSet findresource begin 12 dict begin begincmap}%
    \immediate\write\unicodefile{/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def}%
    \immediate\write\unicodefile{/CMapName /#1-UCS def /CMapType 2 def}%
    \immediate\write\unicodefile{1 begincodespacerange <00> <FF> endcodespacerange}%
    \immediate\write\unicodefile{#2 beginbfchar #3 endbfchar}%
    \immediate\write\unicodefile{endcmap CMapName currentdict /CMap defineresource pop end end}%
    \immediate\closeout\unicodefile}
  \mathcmap{lmsy}{31}{%
    <00> <2212> <02> <00D7> <03> <2217> <08> <2295> <14> <2264> <15> <2265>
    <20> <2190> <21> <2192> <24> <2194> <28> <21D0> <29> <21D2> <2F> <221D>
    <30> <2032> <31> <221E> <32> <2208> <36> <0338> <37> <007C> <39> <2203>
    <3A> <00AC> <3E> <22A4> <3F> <22A5> <5E> <2227> <5F> <2228> <62> <230A>
    <63> <230B> <64> <2308> <65> <2309> <66> <007B> <67> <007D> <6A> <007C> <6B> <2225>}
  \mathcmap{lmex}{10}{%
    <00> <0028> <01> <0029> <02> <005B> <03> <005D> <10> <0028> <11> <0029>
    <50> <2211> <58> <2211> <5F> <22C1> <73> <221A>}
  \AtBeginDocument{%
    }
  \newcommand{\mathtextspan}[2]{#2}
\else
  \newcommand{\mathtextspan}[2]{\pdfliteral direct{/Span << /ActualText <FEFF#1> >> BDC}#2\pdfliteral direct{EMC}}
\fi
\let\shortmapglyph\mapsto
\let\longmapglyph\longmapsto
\renewcommand{\mapsto}{\mathrel{\mathtextspan{21A6}{\shortmapglyph}}}
\renewcommand{\longmapsto}{\mathrel{\mathtextspan{27FC}{\longmapglyph}}}
\theoremstyle{definition}
\newtheorem*{maintheorem}{Main theorem}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcommand{\paperdoi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\eprint}[1]{\href{https://eprint.iacr.org/#1}{IACR ePrint #1}}
\newcommand{\oracle}[1]{\mathsf{#1}}
\title{Single-Execution Tight Fully Dynamic Group Signatures and Accountable Ring Signatures from Plain LWE}
\author{Peiwei Wu, Qian Peng\thanks{Corresponding author. Email: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}}}
\date{2027-01-02 (revised 2027-01-03)}

\begin{document}
\maketitle

\begin{abstract}
Our fully dynamic group signatures remain valid for their certified epoch after
revocation. In our accountable ring signatures the signer chooses the ring and a
validated opener. Both schemes allow adaptive openings and member-key disclosure,
but anonymity requires the challenged opening credential to remain private.

An opening can influence which authority is challenged later. The signer encrypts one
identity twice; the opener privately retains just one secret. A symmetry of completed
transcripts lets us charge inconsistent openings in one experiment. We combine it with
simultaneous witness extraction and a signed comparison chosen before the adversary
starts. From polynomial-modulus decisional Plain LWE,
with an honest reusable common reference string and no random oracle, we obtain
advantage loss at most 16 and zero additive error at every parameter, independent of
population, query and epoch counts. Each directed reduction uses one LWE input, starts
the adversary at most once and charges setup and oracle work. We also obtain ordinary
ring signatures without opening.
\end{abstract}

\section{Membership at the signing epoch}\label{sec:1}

An applicant answers a Join invitation. The issuer admits the key, and the new
member signs under a certified snapshot of the active set. The issuer then revokes
the key. The signature still verifies against the original snapshot, but it does not
establish current eligibility. A verifier who requires the new epoch needs the new
update. Neither check establishes when the member actually signed.

\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
 & Fully dynamic group & Accountable ring \\
\midrule
Membership & Issuer certifies admissions and removals & Signer names the ring \\
Opening & Group key designates a separate opener & Signer selects a validated opener \\
Public judgment & \multicolumn{2}{l@{}}{Anyone can check the opener's attribution of this signature to an eligible key.} \\
\bottomrule
\end{tabular*}
\end{center}

\begin{maintheorem}
In the honest common reference string (CRS) model with erasures and classical
queries, the constructions in \S\ref{sec:5} have perfect correctness on eligible
honest inputs. For fully dynamic group signatures (FDGS), accountable ring signatures
(ARS) and ordinary ring signatures, let $a$ be a directed advantage of a polynomially
clocked adversary $\mathcal A$ in \S\ref{sec:6}. There is a bit test $D$ on one
decisional learning with errors (LWE) input of \S\ref{sec:2} such that
\begin{equation}\label{eq:1}
  a\le 16\,\mathrm{Adv}_{\mathrm{LWE}}(D),\qquad
  \#\mathrm{starts}_D(\mathcal A)\le 1,\qquad T_D=O(T_{\mathrm{game}}).
\end{equation}
The loss bound $K=16$ includes the union of integrity wins, with zero additive
error at every parameter. Absolute left--right advantage uses the maximum over two fixed tests,
one per orientation; neither test runs the other.
\end{maintheorem}

Uniform adversaries give uniform distinguishers. With nonuniform classical or quantum
advice, the distinguisher inherits the same convention. The proof covers quantum
polynomial time under the corresponding decisional assumption: oracle messages are
classical, so on matching histories we maintain identical conditional states and couple
the next classical outcomes. We never copy advice, rewind or give coherent access.
Section~\ref{sec:10} specifies the quantifiers for both orientations.

Our sole computational assumption is uniform-secret, polynomial-modulus decisional
Plain LWE. ``Plain'' does not mean setup-free. The CRS, initial key lengths and
public parameters are independent of population and query bounds. The issuer's
private authentication state and the public history can grow. Parties erase fresh proof
and signing coins after use. The large polynomial costs preclude any claim here of
compactness or practicality. The clock in \S\ref{sec:9.2} covers the whole experiment.

\subsection{Opening before the first challenge}

An adversary can ask for an opening before deciding which handles to challenge.
After a challenge, only its exact context--signature pair is excluded from opening
across all handles. A different proof on the same ciphertexts still goes through verification.
One secret at each authority suffices to answer early queries. We need the final set
of challenged handles only when comparing completed runs.

The two reductions below use an honest CRS and no random oracle. Each row concerns
one test for a directed game of that construction. Our group verifier takes the
certified signing epoch explicitly.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}lcccclY@{}}
\toprule
Reduction & LWE inputs & Loss & Additive & Trials & Adversary starts & Time \\
\midrule
v1.0.0~\cite[\S\S 1, 12]{previous} & 1 & $16/3$ & 0 & $2M_0^2+1$ & At most 1 per trial & Polynomial repetition \\
This paper, \eqref{eq:1} & 1 & $\le 16$ & 0 & No repeats & At most 1 total & $O(T_{\rm game})$ \\
\bottomrule
\end{tabularx}
\end{center}
Here $M_0$ is the earlier paper's padded mixture size, unrelated to the side-zero
experiment in the anonymity proof or to the proof width $M$. A trial need not start
the adversary. The earlier bound gives no constant time ratio. Ours charges setup, oracle work
and adjudication. We improve the start bound, not the loss factor.

The earlier matrices at hidden positions were public translates of one matrix.
Fresh secret shifts on the responses leave the matrices unchanged, so their differences
remain fixed. Independent blocks cannot
realize that joint law. A uniformly random adjacent comparison in an
$\ell$-step chain with endpoint probabilities $p_0,p_\ell$ yields signed gap
$(p_0-p_\ell)/\ell$. Repetition compensated for this factor in that embedding
and averaging rule; the argument does not apply to all reductions.

One secret now projects an entire block of evaluation samples. A separate bit key,
whose secret we know when replacing the block, determines the offsets. Once the
matrices are uniform, that key can change along with independent opening slots.
Sections~\ref{sec:3} and~\ref{sec:4} establish extraction in the real CRS and witness
privacy in a temporary hiding mode. The circuit accepts either the application
witness or a private authorization.

Flipping the private slot selectors of exactly the challenged handles pairs the good
runs (\S\ref{sec:7.3}), including their early opening replies. A faithful opening and a
member's authorization are distinct obligations: we prove universal opening properties in real setup and
change proof modes only for efficiently testable freshness events (\S\ref{sec:8}).
With at most twelve signed comparisons and one more index for statistical errors,
a single draw from sixteen suffices. No baseline run or majority vote is needed.
Section~\ref{sec:comparison} compares the security models and prior constructions.

\section{Parameters and one decision input}\label{sec:2}

One decision input can supply both proof keys and opening keys.
For security parameter $\lambda\in\mathbb N$, let $n=\max(2,\lambda)$ and set
\begin{equation}\label{eq:2}
\begin{gathered}
 r=\lceil\log_2(2n)\rceil,\quad u_*=2^r,\quad d=64r,\quad q=2^d=u_*^{64},
 \quad k=nd,\quad M=(n+1)d,\\
 L=64M,\quad \omega=\lceil\log_2(16M)\rceil,\quad W=2^\omega,\quad
 T=64(k+1),\quad B=nT,\quad \delta=2^{-7k}.
\end{gathered}
\end{equation}
Residues have $d$ canonical bits in low-to-high order. Absolute values on residues use
representatives in $[-q/2,q/2)$. Each row is a sample. The required margins are
\begin{equation}\label{eq:3}
 8LWB<q,\qquad 22dkM^2 B<q,\qquad 64kB<q.
\end{equation}
Indeed $u_*\ge4$, $k\ge256$, $k+1\le M\le 64u_*^2$, $d\le64u_*$, $B\le 2^{12}u_*^3$, and
$16M\le W<32M$. The first two left sides are at most $2^{38}u_*^7$ and $2^{41}u_*^{10}$
respectively, and the third is smaller than the first. Also $q<(4n)^{64}$. No circuit size
enters \eqref{eq:3}.

A decision input of polynomial length $t$ has uniform $A\in\mathbb Z_q^{t\times n}$ and either
\[
 y=As+e,\qquad s\gets U(\mathbb Z_q^n),\qquad
 \Pr[e_j=z]\ \propto\ \exp(-z^2/n^2)\quad(z\in\mathbb Z)
\]
or independent uniform $y$. Errors are mutually independent and independent of $A,s$.
Write $g(D)$ for the probability of one under the first law minus that under the second, and
$\mathrm{Adv}_{\mathrm{LWE}}(D)=|g(D)|$. Only local sampling is bounded; the assumption uses the exact integer law.

\textbf{Finite coins.} Truncation to $[-B,B]$ omits mass at most $4e^{-T^2}$ by comparison
with geometric tails of ratio $\exp(-2B/n^2)<1/2$ and weight one at zero.
For $m_b=2B+1$ and $p=T+2\lceil\log_2 m_b\rceil$, the sampler computes all retained weights to
absolute error $2^{-p}$ with rational arithmetic and clamps to $[0,1]$, keeping weight one at
zero. Truncating the Taylor series of $e^{-x}$ before term $j=\lceil 8(T^2+p)\rceil$ suffices,
since the remainder for $0\le x\le T^2$ is at most $(eT^2/j)^j$ using $j!\ge(j/e)^j$ by
integration of $\log$. After normalization it rounds cumulative probabilities down on the $2^{-p}$ grid
and inverts with a uniform $p$-bit integer. Normalization costs at most $m_b2^{-p}$ in total
variation by the triangle inequality and denominator at least one. Rounding costs at most
$m_b2^{-p}$. The total is below $\epsilon=2^{-20k}$. Polynomial degrees, entry counts and bit
lengths of rational sums and products give a fixed polynomial-time sampler. In particular
$\Pr[|e_j|>B]\le\epsilon$ for the exact law.

\textbf{Disjoint blocks.} To supply independent keys from one input, the reduction splits
the rows into blocks $(A_j,y_j)$ and replaces $y_j$ by $y_j+A_j a_j$ with fresh independent
uniform $a_j\in\mathbb Z_q^n$, then discards the shifts. Conditional on $s$, the secrets
$s+a_j$ are independent and uniform, with joint law independent of $s$.
Each genuine block retains one common secret. Uniform responses stay jointly uniform given
shifts and matrices. The reduction reserves blocks in creation order, ignores unused blocks
and never receives the secrets. Coupling to implemented genuine keys costs at most the number
of rows used times $\epsilon$. For example, joint restoration in \S\ref{sec:7} assigns rows $1$ through $L$ to
the proof bit key and rows $iL+1$ through $(i+1)L$ to the nonretained slot of opener $i$ for
$1\le i\le N_o$. The shifts are independent of all selectors and prior interactions.

We measure total variation by half the sum of pointwise absolute differences in probability.
Matching the common mass at each point gives precisely this mismatch probability. Applying
that coupling conditionally up to the first mismatch adds the adaptive costs. For bounds
uniform over histories at fixed setup we sum before averaging over the original setup law.

\section{Bit keys and the residual proof}\label{sec:3}

Opening relies on agreement among all fitting secrets. In the proof system the same
decoding margin lets one secret recover a common assignment across predicates.

\subsection{Bit keys}\label{sec:3.1}

A genuine bit key $K=(A,y)$ has $L$ rows of the implemented first law with secret $v$. A secret
fits if $\|y-Av\|_\infty\le B$ in centered residues. In a uniform key the entries are
independent and uniform. For a bit $b$ and an integer vector $R$ write
\[
 E_K(b;R)=(A^\top R,\ y^\top R+bq/2)\pmod q .
\]
Standard coins are independent fair bits in $R\in\{0,1\}^L$. We write $\mathrm{Enc}$ for
bitwise string encryption with independent standard coins. A pair $(a,z)$ decodes to one
if its residual $z-v^\top a$ lies in $[q/4,3q/4)$ modulo $q$, and to zero otherwise, even
for malformed values of the correct shape. Pair addition and subtraction add and subtract
seeds and XOR the bits. For \textbf{every} fitting secret and $\|R\|_\infty\le W$, the error
around $bq/2$ has magnitude at most $LWB<q/8$, even for adversarial keys with fitting witnesses.

At fixed $K$, write $\beta_K$ for the distance between a standard encryption of zero and a
uniform pair. The distance is the same for one. More generally if binary $R$ and side data $Y$ are
jointly independent of uniform $K$, the expected distance of $(Y,E_K(b;R))$ from
$(Y,\text{fresh uniform pair})$ at a fixed bit is bounded by
\begin{equation}\label{eq:4}
 \frac12\sqrt{2^M\,\mathbf E_Y\sum_R \Pr[R\mid Y]^2}.
\end{equation}
Distinct binary inputs differ by a unit in some coordinate, so their images under a uniform
key agree with probability $2^{-M}$ even for this composite modulus. At fixed $Y$ the output
collision probability minus $2^{-M}$ equals the squared Euclidean distance from uniform.
The conditional input collision probability bounds its average over keys. Two applications
of Cauchy--Schwarz, first to the outputs and then to $K,Y$, give the claim. In particular $\mathbf
E\beta_K\le 2^{(M-L)/2}/2$.

\subsection{Circuit and proof key}\label{sec:3.2}

Each bounded polynomial-time check on public input and private witness has a uniform
Boolean circuit. In an unrolled tape computation with a head/state marker, end markers
and absorbing final states, each cell and its neighbors determine its next decorated symbol.
Disjunctions of conjunctions with fan-in two realize this fixed local table. Direct bit
circuits also suffice for the fixed hash, encryption and checks.

Unary predicates fix public inputs and constants. Each gate predicate checks its inputs
and output, and the circuit must output true. Each argument occurrence gets its own wire
copy, with binary equalities linking consecutive copies. Arity ranges from one to three;
each copy occurs at most three times, though we allow four. Evaluation extends a witness
to a satisfying assignment. The converse follows by equality and gate induction, filling
unused private inputs with zeros. Let $V,J$ count variables and predicates in fixed order.

The proof key is one bit key $K_P$ and $k$ matrices $D_i\in\mathbb Z_q^{(n+1)\times M}$. Write
$G$ for the $M$ columns $2^b e_j$ in coordinate then digit order, where $e_j$ is the
corresponding unit vector. For a vector $z$ write $[z]$ for its $M$ bits, so $G[z]=z$.

\begin{center}
\begin{tabularx}{\linewidth}{@{}llY@{}}
\toprule
Mode & Bit key & Evaluation matrices \\
\midrule
$\mathsf E$ (real) & Genuine, secret $v$ & One genuine block of $kM$ rows with offsets \\
$\mathsf I$ & Genuine & Independent uniform \\
$\mathsf H$ & Uniform & Independent uniform \\
\bottomrule
\end{tabularx}
\end{center}

In $\mathsf E$, write $x$ for the $k$ bits of $v$. The rows of the fresh block, including their
responses, become columns in groups of $M$. Adding $x_iG$ to group $i$ gives
$D_i$. If $s'$ is the block secret and $\nu=(-s',1)$ then
\begin{equation}\label{eq:5}
       \nu^\top D_i=x_i\nu^\top G+\xi_i^\top,\qquad
       \|\xi_i\|_\infty\le B.
\end{equation}
For $\mathsf E\leftrightarrow\mathsf I$ the reduction generates $K_P,v$ locally and offsets
the entire challenge block with $x$. Translation preserves uniformity conditional on $v$.
For $\mathsf I\leftrightarrow\mathsf H$ the matrices are already uniform, so a decision
block supplies $K_P$. Other independent bit keys can change at this same step by \S\ref{sec:2}.
The first step uses one common projection secret across \textbf{all} columns.

\subsection{Proof and verification}\label{sec:3.3}

For a satisfying assignment $(b_i)$ the prover commits once per variable to
$U_i=E_{K_P}(b_i;R_i)$ with standard coins. For a predicate $P$ of arity $l$ it repeats
the following $M$ times, with fresh coins for each argument occurrence in each repetition.

\begin{enumerate}
\item For each occurrence of variable $i$, the mask $m$ is fair and the seed $u$ is uniform in
$\{0,\ldots,W-1\}^L$. Publishing $F=E_{K_P}(m;u)$ leaves the share $U_i-F=E_{K_P}(b_i\oplus
m;R_i-u)$.
\item For the local mask vector $\mathbf m$, the prover commits to all $2^l$ bits
$P(z\oplus\mathbf m)$ in lexicographic index order $z$, with independent standard seeds.
\item The first messages determine the $M$ challenge bits for this predicate by
\S\ref{sec:3.4}. On zero the prover opens every $F$ with seed in $[0,W-1]^L$ and the whole
table with binary seeds. The verifier checks the table against the opened masks. On one
the prover opens each $U_i-F$ to a bit $a$ with seed in $[1-W,1]^L$ and, with a binary
seed, just the table entry indexed by these bits. That entry must be one.
\end{enumerate}

After the global commitments come all first messages and finally the responses, in predicate,
repetition and position order. Verification recomputes challenges and checks every bit,
domain and opening equation exactly. Offset seed coordinates take $\omega+1$ bits after
adding zero or $W-1$ according to domain. Table answers take $1+L$ bits, all zero for
unopened rows. All lengths are fixed. For a correct assignment $a=b_i\oplus m$ selects a true entry. Every honest
tape supports both responses for every public proof key.

\subsection{Local challenges and simultaneous extraction}\label{sec:3.4}

In mode $\mathsf E$ a prediction $f_j$ for repetition $j$ lets us recognize a response
that certifies the predicate on the global bits. Using $v$, the predictor tests whether
the residual of each $F$ lies in one of the disjoint strips
\[
       m q/2+[-q/8,q/8)\pmod q,\qquad m\in\{0,1\}.
\]
It reads off $m$ and applies ordinary decoding to every table entry. It predicts zero
exactly when all strip tests pass and the decoded table is correct for those masks.

An accepted zero response forces prediction zero by \eqref{eq:3}. An accepted one response with
prediction zero enforces the predicate on the \textbf{global decodings of the $U_i$}. The
residual of $F$ plus the residual of the opened difference stays strictly within $q/4$ of
$(m\oplus a)q/2$. The selected entry decodes to one by its opening. Its value in the predicted
table is the predicate on those global bits. No opening of $U_i$ or seed for any unselected
entry was assumed.

The predictor has a public branching program on the unknown bits $x$. For a public pair $(a,z)$
it needs just the high three digits of
\[
       z+\sum_{h=1}^n\sum_{b=0}^{d-1}x_{h,b}(-2^b a_h\bmod q)
       \pmod q .
\]
These determine both interval tests, endpoints included. Column addition proceeds from low
to high. To the carry and column bit of $z$ the program adds the products of the $k$ secret
bits, read in order, with their public coefficient digits. It outputs the low bit and carries
half the sum rounded down. A carry bounded by $k$ limits the sum to $2k+1$, preserving
the carry bound. For at most three
masks and eight entries the program retains the last three digits, masks and a failure flag.
Unrolling with states for counters, accumulator and constant-size flags gives polynomial
size and at most $d_0=11dk$ secret reads per path, including reads for zero coefficients.

The terminal vector $bG_j$ encodes output bit $b$ in repetition $j$. At a node reading $x_i$
the public evaluation combines the two child vectors in reverse topological order as
\[
                  z=z_0+D_i[z_1-z_0]\pmod q .
\]
By \eqref{eq:5} its projection by $\nu^\top$ equals the projection of the selected child plus
$\xi_i^\top[z_1-z_0]$, with lift of magnitude at most $MB$. The selected path accumulates at
most $d_0 MB$, even with dependent child values and repeated secret reads. Summing the $M$ roots
for this predicate gives $Z$ and hence the public challenge
\begin{equation}\label{eq:6}
                      c=[Z+(q/2)e_{n+1}].
\end{equation}
If $c=f$, then $\nu^\top(Z-Gf)=-q/2\bmod q$, whereas the lift has magnitude bounded by
$d_0 M^2 B<q/2$. Thus each predicate has a disagreement. Acceptance forces it to be a one
response with prediction zero, so all predicates hold on the same decoded assignment. Decoding
once with $v$ and undoing the equality chains extracts a witness from \textbf{every} accepted
proof simultaneously, with no setup exception in the implemented mode $\mathsf E$.

\section{Witness privacy, hashing and authentication}\label{sec:4}

Extraction concerns accepted proofs. To answer adaptive queries without a member's
secret we also need to change witnesses and to recognize previously issued proofs.

\subsection{Statistical witness changes in hiding mode}\label{sec:4.1}

For fixed $K_P=K$ and any evaluation matrices, the distance between honest proofs from two
satisfying assignments for one public input is at most
\begin{equation}\label{eq:7}
       S\Theta_K,\qquad S=2V+16MJ,\qquad
       \mathbf E_{K\ {\mathrm{uniform}}}\Theta_K\le\delta .
\end{equation}
The estimate is uniform over the assignments and input. All coins of this invocation are fresh.

We first replace the table commitments by uniform pairs. Given the masks and first messages,
we resample each opened table seed conditional on its commitment and required bit, with a
fixed dummy on empty fibers. This describes measures only. Before replacement it is exact:
the independent table seeds influence challenges only through their commitments. Product
coupling costs at most $8MJ\beta_K$. After replacement the revealed masks suffice at zero;
at one we need only the disclosed index and a bit equal to one. These rules also apply to
unsatisfying intermediate assignments.

The difficulty in changing one bit is that its $s\le4M$ positions, counting repetitions,
share a seed. For a \textbf{proposed} challenge pattern $c\in\{0,1\}^s$ the bits that would
be revealed are independent and fair for either assignment bit. The revealed seeds $Y$
consist of fresh $u$'s at zeros and differences $R-u$ at ones, sharing the same binary $R$
throughout. Their joint law is independent of the bit. Given $U$, the answers and the
pattern, one recovers each $F$ directly at zeros and by subtraction at ones.

For $s_1$ ones, changing a coordinate of $R$ from zero to one shifts each difference range
by one. All observed differences lie in the overlap with probability $(1-1/W)^{s_1}$.
There the posterior bit is fair; elsewhere supported data determine it. The posterior
factors by coordinate. Since $s_1/W\le1/4$,
Bernoulli's inequality gives
\begin{equation}\label{eq:8}
 \mathbf E_Y\sum_R\Pr[R\mid Y]^2
   =\left(1-\tfrac12(1-1/W)^{s_1}\right)^L
   \le (5/8)^L\le 2^{-L/2}.
\end{equation}
For this pattern $\gamma_{K,s,c}$ measures the distance between $(Y,U)$ and the law retaining
$Y$ but replacing $U$ by an independent uniform pair. Bit translation preserves this distance.
Equation~\eqref{eq:4} gives
expectation at most $2^{(M-L/2)/2}/2$. Thus with
\[
 \Gamma_K=\sum_{s=0}^{4M}\sum_{c\in\{0,1\}^s}\gamma_{K,s,c},
 \qquad \Theta_K=\beta_K+\Gamma_K
\]
we have $\mathbf E\Gamma_K\le 2^{4M+(M-L/2)/2}=2^{-23M/2}$. The bound on
$\mathbf E\beta_K$ in \S\ref{sec:3.1} now gives~\eqref{eq:7}.

To recover the actual law, fix the uniform table strings and the other variables' coins.
From the proposed data we reconstruct first messages, recompute \textbf{all} challenges,
discard mass on disagreement with the pattern and complete responses by the common rules.
This map is the same for either bit. Restriction and postprocessing contract half the sum of
absolute differences even for subprobability measures, so this piece costs at most
$2\gamma_{K,s,c}$ via uniform $U$. Summing recovers the true laws even for shared challenge
bits, without division by rare pattern probabilities. Changing all variables and restoring
the tables costs $2V\Gamma_K+16MJ\beta_K$, proving \eqref{eq:7}.

Any auxiliary history may be fixed before a fresh tape. Thus $F_0$ adaptive proofs of size
factor at most $S$ under one hiding key cost at most $F_0 S\delta$ by \S\ref{sec:2}. For
uniform external keys the analogous bound at fixed keys is $2F_1\sum_i\beta_{K_i}$ for at
most $F_1$ changed bit encryptions. Even for adaptive index choices we average over all
reserved independent keys.

\subsection{One global hash}\label{sec:4.2}

All roles have separate domains. Encodings have canonical type tags and lengths, for instance
fixed widths where determined, a prefix on each variable field $z$ of $1^{|z|}0$, and explicit
list counts. Wrong shapes, noncanonical values, nonzero padding and trailing data are rejected.

For uniform $A_H\in\mathbb Z_q^{2k\times n}$, compression maps two $k$-bit blocks to the $k$ bits of
$A_H^\top$ times their binary concatenation. For serialized input $z$ we prepend the fewest
zeros making $z\,1\,0^{|z|}$ block-aligned. Starting at $0^k$, repeated compression of state
and next block gives $H(z)$. Trailing zeros determine $|z|$ and thus the stream length,
ruling out proper block suffixes. Tracing a collision backward must therefore reveal distinct
compression inputs with equal outputs, since otherwise the streams coincide or one is a proper
suffix. Their input difference gives $w\in\{-1,0,1\}^{2k}$, nonzero, with
$A_H^\top w=0$.

Suppose an efficient procedure selects a collision with probability $p_c$. The test assigns
the first $2k$ decision rows to $A_H$ and withholds their responses throughout the procedure.
It returns one exactly for a selected collision with $|y^\top w|_q\le 2kB$. Every collision
passes for implemented genuine errors. For uniform responses the conditional pass
probability is $(4kB+1)/q\le1/2$ by a unit coordinate, regardless of how the collision was
selected without $y$. Thus this test $D_H$ satisfies
\begin{equation}\label{eq:9}
                        p_c\le 2g(D_H)+4k\epsilon .
\end{equation}
A hash comparison always generates the other keys locally. One test can collect the first
collision found anywhere in one execution.

\subsection{Long secrets and one-time signatures}\label{sec:4.3}

For a fresh $8k$-bit uniform secret $u$ with public $k$-bit digest $H(\mathrm{role},u)$,
the probability of a correct guess is at most $\delta$ as long as the secret has affected
the view only through this digest. Fix the hash and history at allocation. For each digest,
the sum of guess probabilities on its fiber cannot exceed one. Summing over at most $2^k$ digests
and dividing by $2^{8k}$ gives the bound. We stop at first use or exposure of the secret
itself and count no success there, without conditioning on survival to the guess. Summing
over allocation and observation numbers covers adaptive choices. For a candidate with the
right digest, a distinct preimage gives a collision.

A one-time key has independent long secrets $u_{j,b}$ for $j=1,\ldots,k$ and $b=0,1$.
Their digests, with position and bit in the domain, form the list $P$ with public tag
$v_o=H(\mathrm{otsKey},P)$. A signature on $z$ gives $P$ and the openings selected by the bits of
$H(\mathrm{otsMsg},z)$. Verification checks the tag and every opening. Against one signature, any different
accepted message-signature pair at that tag gives a collision or an unused-secret guess. A
changed $P$ collides at the tag. Changed messages with unchanged digest collide there, and
changed digest bits require an unused opening. For an unchanged message and $P$ a changed
opening collides. For an unused key the first required opening suffices. The position is
chosen before consulting the unused secret. This proves the strong form including new signatures on an
old message.

\subsection{\texorpdfstring{T\kern0.02em ree}{Tree} authentication}\label{sec:4.4}

An independent one-time key at the root authenticates many messages through a binary tree.
For message $z$ the path of depth $k$ follows the bits of $H(\mathrm{address},z)$. On first
visiting an internal node the signer generates independent child keys, signs the tagged
ordered pair of child tags once and caches the answer. At a leaf it signs the tagged
\textbf{address digest} once and caches that signature. The verifier checks all $k$ signed
ordered pairs and the leaf signature from the root tag. Only these returned data leave the
private state. Repetitions, including address collisions, reuse the same path without
counter exhaustion.

For an accepted path on a message never authenticated at this root, an equal earlier address
gives a collision. Otherwise the first new or changed pair under a known node carries
a one-time forgery. If all pairs match, the leaf was unused and its
signature is a forgery. The leaf check is needed because a sibling visit creates its key. This
analysis allows disclosure of the entire issued paths. All unopened secrets still enter only
through their digests. Comparison with the particular node or first relevant issued tag in
the log works even if independently generated public tags coincide, without conditioning on
uniqueness. For a disclosed root the argument applies only to events before disclosure.

\section{Constructions}\label{sec:5}

The group and ring signers prove membership in the same way. What differs is how
the verifier obtains the set and whether anyone can open the signature.

\subsection{Public data and proof interface}\label{sec:5.1}

Setup publishes $A_H$, a fresh \S\ref{sec:4.4} root tag $V_S$ and the \S\ref{sec:3} proof key
in $\mathsf E$. It erases all secrets. Security experiments may keep $v$ for decoding and the
root state for simulation. Neither is a member, issuer or opening secret.

A member takes a fresh $8k$-bit secret $u$ and public identity $p=H(\mathrm{member},u)$. The
entire member generation tape is $u$. A ring is a nonempty sorted set of distinct $k$-bit
identities. Other entries need no ownership proof. The exact context can bind extra ordering
or names. In a group the judged identity is the user's key, regardless of display names.

Keys address a binary tree of depth $k$. A leaf hashes a tagged presence bit; an internal
node hashes the tagged level and two ordered digests. Precomputed empty digests per level
leave only nondefault paths to store, at most $1+k|R|$ nodes for set $R$. A membership path
has $k$ sibling digests. Comparing a valid path for an absent key with its actual path to
the same root gives a collision at the leaves or the first merging parent with distinct
inputs. The comparison retains the actual tree.

Write $\mathbf K=(K_0,K_1)$ for an ordered raw opening key and $\mathbf c=(c_0,c_1)$ for two
encryptions of $k$ bits. A retained opening credential $(i,s)$ fits if $i\in\{0,1\}$ and $s$
fits $K_i$. Let $X$ contain a role, $H(\mathrm{context},C)$ for the exact external context $C$,
and the following explicit fields. These form one disjoint union with canonical zero padding
and distinct tags for Group and Account.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}llY@{}}
\toprule
Role & Fields & Application witness and check \\
\midrule
Key & $\mathbf K$ & Fitting secrets for \emph{both} slots \\
Join & $p$ & $u$ with member digest $p$ \\
Ring & $r_S$ & $p,u$ with that digest and a path to the set root $r_S$ \\
Group, Account & $r_S,\mathbf K,\mathbf c$ & Ring witness and binary coins for
  $c_i=\mathrm{Enc}_{K_i}(p)$ in both slots \\
Judge & $\mathbf K,\mathbf c,p$ & One fitting $(i,s)$ with $\mathrm{Dec}_{s}(c_i)=p$ \\
\bottomrule
\end{tabularx}
\end{center}

The circuit has the public hash key, $V_S$, $X$ and a one-time tag $v_o$ as inputs. It verifies
one branch selected by a witness bit, requiring zero padding for unused fields.

\begin{itemize}
\item Branch 0 checks the application predicate in the table.
\item Branch 1 checks a \S\ref{sec:4.4} authentication under $V_S$ of
$(\mathrm{simulation},v_o)$.
\end{itemize}

All circuit fields have fixed lengths depending only on \eqref{eq:2}. Hashing unbounded public
contexts, checking histories, and checking the final one-time signature occur \textbf{outside}
the circuit. In particular no circuit verifies a copy of its own proof. The context digest is
bound by the signature below even when the application predicate does not inspect it.

The prover samples a fresh one-time key with tag $v_o$, makes the \S\ref{sec:3} proof $P_0$
on branch 0 and signs the exact tuple $(\mathrm{proof},X,v_o,P_0)$ with that key. It returns
$\pi=(v_o,P_0,\tau)$, where $\tau$ is the signature. The verifier checks syntax, the one-time
signature and the \S\ref{sec:3} proof for the reconstructed input.

The simulator samples a fresh key by the same rule, authenticates $(\mathrm{simulation},v_o)$
with the private tree, proves branch 1 and signs as above. This works for arbitrary $X$. Only
the experiments keep the tree and log issued $(X,\pi)$ with their original public contexts
and issuance roles. A real member signs without state.

The reductions need two properties, each in a different proof mode.

\begin{enumerate}
\item In $\mathsf H$ any adaptive family of challenger proofs on true statements can be changed
to simulations for the cost in \eqref{eq:7}. Both sides generate the same private tree paths,
invisibly if needed, independently of the fresh proof tapes. On each matching history both
witnesses are available. The final one-time signature and all visible continuation are common
postprocessing. No private proof tape is later disclosed.
\item In $\mathsf E$ compare a verified $(X,\pi)$ with the exact simulation log at the
current prefix. An exact match with equal context identifies a logged reply; with unequal
context it gives a hash collision. A changed role or explicit field changes $X$. For an
unlogged pair, even a fresh proof of an old statement, decode by \S\ref{sec:3.4}.
Branch 0 returns the application witness. On Branch 1 with an old tag $v_o$, compare with
the first simulated proof at that tag: the signed tuple or the one-time signature differs,
so \S\ref{sec:4.3} applies. With a new tag the decoded authentication is on a new message
under the simulation root, so \S\ref{sec:4.4} applies. Either Branch-1 case gives a hash
collision or an unused-secret guess without consulting future queries.
\end{enumerate}

\subsection{Opening keys and accountable rings}\label{sec:5.2}

The opener needs both secrets to certify its key but only one to open. It generates two
independent genuine bit keys with secrets $(K_i,s_i)$ and proves Key on
$(\mathrm{key},\mathbf K)$ with both secrets. The public authority $O$ consists of $\mathbf K$
and this proof, which validation checks. The opener draws an independent fresh fair selector
$\sigma$, keeps $(\sigma,s_\sigma)$ and erases the other secret and setup coins. Experiments
may privately keep both locally generated secrets. Corruption reveals only the retained credential.

An accountable ring signer validates the authority, checks the ring and its own eligibility,
and binds context $C=(\mathrm{ars},O,R,m)$ for message $m$. It independently encrypts its $p$ in
\textbf{both} slots and returns $\Sigma=(\mathbf c,\pi)$ where $\pi$ proves Account with the path,
member preimage and encryption coins. The verifier reconstructs the statement, validates the
authority, recomputes the root and checks the proof. Members may choose different validated
authorities in different rings.

The opener verifies the signature, checks that its credential fits the stated raw key,
decrypts its slot and checks membership of the resulting $p$. Any failed check gives failure.
Otherwise it returns $p$ and a Judge proof on $(\mathrm{judgment},C,\Sigma)$ using the credential.
Anyone can check the signature, membership and Judge proof. The slot and secret remain private
witnesses. Groups use the same procedures with the context, active set and role below.

\subsection{\texorpdfstring{F\kern0.02em ully}{Fully} dynamic groups}\label{sec:5.3}

Independently of the opener, the issuer generates a \S\ref{sec:4.4} root $V_I$ and keeps its
evolving private state. The group verification key $g$ contains a fresh $k$-bit identifier,
$V_I$ and $O$. The issuer starts a public linear history at epoch zero by authenticating
$(\mathrm{history},g,\varnothing)$ under $V_I$. Each new certified information string $I$
contains a list of transitions and the final tree authentication of
$(\mathrm{history},g,\text{list})$. The epoch is the list length.

\begin{itemize}
\item \textbf{Join.} The issuer gives the applicant $g$ and a fresh session identifier, for
example an increasing integer. The user checks the group format and authority, locally
generates or reuses a member key, and sends $p$ and a Join proof on
$(\mathrm{enroll},g,\mathrm{session},p)$. The issuer checks the invitation, proof, unused
session and that $p$ has never appeared. It appends this exact admission record, signs the new
history and returns the certified information. The applicant checks it including inclusion of
the exact record and activity before accepting. The member retains its own key and public
records only. The issuer receives no preimage or secret key as part of enrollment. Pending
sessions may be interleaved and admission updates are serialized. An admission is assigned to
the recorded public key even on retransmission.
\item \textbf{Revoke and update.} Removing an active $p$ appends a removal record and certifies
the result. The issuer publishes every new $I$. Members need no private update. A removed key
cannot rejoin; a new key may enroll.
\item \textbf{Validate.} The verifier checks the group and authority, final certificate, all Join
proofs, uniqueness of sessions and identities, and legality of removals by replay. The active
set consists of admitted keys less removals. An empty set permits no signing. The entire public
history can be archived.
\item \textbf{Sign, verify, open and judge.} All four operations refer to the validated $I$,
its active set, the Group role and context $(\mathrm{fdgs},g,I,m)$. Signing checks current
activity. Verification, opening and judging all use the same certificate in $I$. A current
verifier needs the latest update. An archive supplies the original epoch explicitly; a later
removal leaves earlier signatures valid for that epoch.
\end{itemize}

\subsection{Ordinary rings and correctness}\label{sec:5.4}

An ordinary ring needs only member keys and the global CRS. Its signature is the Ring proof on
$(\mathrm{ring},R,m)$ and the root of $R$. Verification checks the ring and proof. There is no
issuer, opening key, identity ciphertext, opening or judgment.

For honest eligible inputs all paths and credentials verify by construction. Tree
authentication always returns a valid path, even on a repeated address. Every honest proof has
a satisfying assignment and answers the public challenges for every tape. In either opening
scheme both ciphertexts decrypt to the intended identity with every fitting credential by
\eqref{eq:3}. The Judge proof is therefore accepted. The history rules give exactly the claimed
active interval. Duplicate admission is inadmissible, including if honest key values happen to
coincide. The security accounting below includes honest identity coincidences.

\section{Formal oracle experiments}\label{sec:6}

An issuer's certificate, a successful Open and an accepted judgment attest to
different facts. Following the distinctions of Bootle et al.\ for ARS~\cite{bootle-ars}
and FDGS~\cite{bootle-acns,bootle-joc}, we specify the registry, history and exposure
policy for separate authorities. Shared terminology need not imply equivalent games.

\subsection{Public inputs, registry and trust anchor}\label{sec:6.1}

Fix the primitive $P\in\{\oracle{FDGS},\oracle{ARS},\oracle{Ring}\}$. The public
predicate $\oracle{Valid}(C)$ checks the canonical encoding and the validations
in \S\ref{sec:5} for the indicated row. For a valid context write $A(C)$ for
the eligible identities and $K(C)$ for the ordered raw opening pair, when present.
\begin{center}
\begin{tabularx}{\linewidth}{@{}llYl@{}}
\toprule
$P$ & Exact context $C$ & $A(C)$ & $K(C)$ \\
\midrule
FDGS & $(\mathrm{fdgs},g,I,m)$ & Active keys after replay of $I$ & $\mathbf K$ in $g.O$ \\
ARS & $(\mathrm{ars},O,R,m)$ & All keys in $R$ & $\mathbf K$ in $O$ \\
Ring & $(\mathrm{ring},R,m)$ & All keys in $R$ & Absent \\
\bottomrule
\end{tabularx}
\end{center}
Here $g.O$ denotes the authority contained in $g$. Write $V(C,\Sigma)$ for
successful verification, including $\oracle{Valid}(C)$, and $J(C,\Sigma,p,\rho)$
for successful public judging, including verification and $p\in A(C)$, with
evidence $\rho$. Equality of contexts or answers means equality of the full
canonical strings, not just of roots, digests, ciphertexts or epoch numbers.
The circuit counts $V,J$ and size factor $S$ in \S\S\ref{sec:3}--\ref{sec:4} are
distinct from these predicates $V,J$ and the signing log $\mathcal S$.

An index identifies a key only within a particular history.
For $I=(L_I,\eta)$, where $L_I$ is the transition list and $\eta$ the final
certificate, let $\mathrm{reg}_I[j]=(s_j,p_j,\pi_j)$ be the admission at
transition $j$ (undefined at removals). Its index is $j$, not the session $s_j$,
an oracle handle or a name provided by the issuer. At prefix length $e$,
\[
 \oracle{Active}_I(j,e)\ \Longleftrightarrow\
 j\le e,\quad \mathrm{reg}_I[j]\text{ exists},\quad
 \text{no removal of }p_j\text{ occurs in }(j,e].
\]
Validation excludes readmission even after removal, so $j\mapsto p_j$ is injective
on admission indices in this history. For $(g,I)$ the unique active record for the
returned $p$ gives its index. Conversely, checking an index means looking up $p_j$,
checking activity at $|L_I|$ and running $J$ on $p_j$. Both directions use the history
in the context. There is no separate writable registry, correspondence across
histories or claim about a key owner's civil identity. In ARS the index is the
position in the sorted ring.

Provenance requires a second choice: which issuer does the verifier trust?
For honest-issuer provenance the challenger generates the designated issuer
and fixes its verification root $V_I^\star$ \emph{outside} the submitted group
information, before giving the public group to the adversary. The relying party
stores this trust anchor. Define
\[
 \oracle{Anchored}(g,I) := [g.V_I=V_I^\star]\ \land\
                      \oracle{ValidateHistory}(g,I).
\]
The second test includes the full group format and \textbf{Validate} rule of
\S\ref{sec:5.3}, including authority, replay and final certificate checks. Pinned
verification additionally requires this predicate. Provenance covers a changed
group identifier or authority under the same root. A different root fails the pin;
success there alone is no forgery against the designated issuer. Without pinning,
the issuer may be malicious. Validation fixes the set and signature context but
does not certify honest provenance.

\subsection{State and transitions}\label{sec:6.2}

Each experiment runs Setup once, gives the public CRS to $\mathcal A$, and
initializes empty tables, logs and flags. In particular $\mathcal S$ records
signatures, $\mathcal E$ applicant answers, $\mathcal H$ certified history
contents and $\mathcal Q$ challenge pairs. It creates any designated authorities
as specified below. Handles are fresh public indices in disjoint tables. The
adversary may interleave polynomially many calls, create its own keys and groups,
supply malicious records, and schedule deliveries, admissions and removals.
Each atomic call begins with parsing. Failed preconditions, bad handles, prohibited
calls and malformed inputs return $\bot$ without a successful transition. All
public checks, including Verify and Judge, are available without permission.

The source of a credential matters even when two sources name the same key.
\begin{itemize}
\item $\oracle{Member}()$ generates $(p_h,u_h)$ as in \S\ref{sec:5.1}, sets
  $x_h=0$, stores the pair at $h$ and returns $(h,p_h)$.
  $\oracle{ExposeMember}(h)$ sets $x_h=1$ and returns $u_h$ and all retained
  public records of that member. It does not delete the handle.
\item $\oracle{Opener}()$ generates the public authority $O_i$, independent fair
  selector and retained credential $d_i=(\sigma_i,s_{i,\sigma_i})$ as in
  \S\ref{sec:5.2}. It sets disclosure and challenge flags $y_i=z_i=0$ and returns
  $(i,O_i)$. Write $\mathbf K_i$ for the raw pair.
  $\oracle{ExposeOpener}(i)$ rejects if $z_i=1$; otherwise it sets $y_i=1$ and
  returns only $d_i$. No oracle supplies the discarded secret.
\item $\oracle{Resolve}(w)$ is an internal operation. On a handle token
  $w=\oracle{Handle}(h)$ it uses $(p_h,u_h)$ and source label $h$.
  On $w=\oracle{Supply}(p,u')$ it checks lengths and
  $H(\mathrm{member},u')=p$, then uses $(p,u')$ and label $\mathsf{sup}$.
  It never compares $u'$ with a stored preimage. A supplied credential is not an
  exposure call and never authorizes an answer on behalf of a handle.
\end{itemize}
Member flags do not restrict signing or challenge eligibility. Exposures are
permanent; repeated allowed exposures return the retained data. Ordinary rings
omit all authority operations. ARS has no issuer, enrollment or update oracles.

In the honest-issuer FDGS game the challenger initializes the group with an honest
opener and independent issuer, publishes $(g^\star,I_0)$ and the opener handle,
and pins $V_I^\star$. It stores issuer flag $x_I=0$, the current list, certified
archive, private authentication state and pending sessions. The issuer follows
these rules while $x_I=0$; applicants can also interact with an adversarial issuer.
\begin{enumerate}
\item $\oracle{Invite}()$ reserves a fresh session $s$ and returns $(g^\star,s)$.
  $\oracle{Answer}(g,s,w)$ checks the group and authority, resolves $w$ to a
  key with source $a$, makes a fresh Join proof $\pi$ for
  $(\mathrm{enroll},g,s,p)$, appends $(a,g,s,p,\pi)$ to $\mathcal E$ and returns
  $(p,\pi)$. It need not see a private issuer table. An adversarial issuer can
  send its own well-formed invitations.
\item $\oracle{Admit}(s,p,\pi)$ requires a pending invitation, an unused
  identity and a valid Join for $(g^\star,s,p)$. It consumes the session, appends
  the exact record and certifies. The adversary need not have obtained the record
  through $\oracle{Answer}$. In particular it controls corrupt applicants.
  $\oracle{Revoke}(p)$ requires current activity, appends the removal and certifies.
  These operations are serialized even if several invitations are pending.
\item To certify, the issuer authenticates $(\mathrm{history},g^\star,L_I)$, installs and
  archives the new $I$ and inserts $(g^\star,L_I)$ into $\mathcal H$ \emph{before}
  returning $I$. This includes the empty list at initialization.
  $\oracle{Info}(e)$ returns the archived information for an existing epoch,
  with the latest epoch as default. Updates require no private member state.
  $\oracle{Finish}(h,g,s,\pi,I)$ accepts only a previously answered handle
  session with validated information containing that exact active admission.
  It retains only the resulting public record. This local receipt does not certify
  a history or create an additional admission.
\item $\oracle{ExposeIssuer}()$ sets $x_I=1$ before returning the private
  issuer state, including the authentication tree, sessions and public archive.
  It releases neither CRS secrets nor the opener credential. Thereafter the
  adversary controls further issuance; no further honest certification is
  logged. Archived information remains available.
\end{enumerate}
In a malicious-issuer experiment the adversary can instead choose $g$ and all
information from the outset. It implements its side of the protocol itself;
there is no provenance event for that issuer. The honest applicant and signing
oracles still check the submitted public data.

$\oracle{Sign}(C,w)$ checks $\oracle{Valid}(C)$, resolves $w$, and requires
$p\in A(C)$. It runs the appropriate signing algorithm, appends $(a,p,C,\Sigma)$ to
$\mathcal S$ with the source label from Resolve and returns $\Sigma$. Current FDGS
signing uses the latest publication. The game also allows an explicitly supplied
validated snapshot and tests eligibility there, without attesting to wall-clock time.

$\oracle{Open}(i,C,\Sigma)$ requires $K(C)=\mathbf K_i$, $V(C,\Sigma)=1$
and $(C,\Sigma)\notin\mathcal Q$, where $\mathcal Q$ is the global log of
earlier successful challenges. It runs Open with $d_i$, returning the identity and
fresh judgment or $\bot$. An adversary with its own credential can run the
publicly specified algorithm locally. Every call uses fresh proof and signing
coins, erased after use. Private experiment logs are not retained user state:
neither they nor challenge coins are returned at exposure. Revealing encryption
coins could identify a challenge signer by recomputation.

\subsection{Anonymity experiments}\label{sec:6.3}

For $b\in\{0,1\}$ the experiment $\oracle{Anon}^P_b(\mathcal A)$ uses the common oracles,
initially $\mathcal Q=\varnothing$. The issuer may be adversarial and member keys may
be known before and after the challenges. One hidden bit governs all calls to the
additional oracle:
\begin{enumerate}
\item $\oracle{Challenge}(i,C,w_0,w_1)$ checks $\oracle{Valid}(C)$ and resolves
  \emph{both} credentials. Both identities must belong to $A(C)$. FDGS and ARS
  require an honestly generated handle $i$ with $K(C)=\mathbf K_i$ and $y_i=0$.
  Ordinary rings omit $i$ and the opener tests.
\item Only then does the oracle generate $\Sigma$ with the resolved signer at position
  $b$. It inserts $(C,\Sigma)$ in $\mathcal Q$, sets $z_i=1$ when applicable and returns
  $\Sigma$. No subsequent decision inspects a challenge signer label.
\end{enumerate}
Consequently, a disclosed handle cannot be challenged, and a challenged handle
cannot be disclosed. The equality test on the ordered raw keys does not require
identical authority certificates. The exclusion in Open is the exact pair test
across \emph{all} handles; it is not a ban on ciphertext reuse. A changed proof,
certificate, message or epoch undergoes normal verification and, if valid and
not itself logged, opening. Openings can precede the first challenge. This includes
the single designated opener as a special case. There is no Open for ordinary rings.

The output is the adversary's bit. For $p_b=\Pr[\oracle{Anon}^P_b(\mathcal A)=1]$
the two directed advantages are $p_1-p_0$ and $p_0-p_1$. For a fair hidden bit and
an output interpreted as a guess, $2\Pr[\mathrm{correct}]-1=p_1-p_0$.

\subsection{Integrity experiments and assessment time}\label{sec:6.4}

For a set $F$ of the failure predicates below, $\oracle{Int}^P_F(\mathcal A)$
runs the same interfaces \emph{without} Challenge. Thus $\mathcal Q$ is empty,
all opener credentials may be exposed and even all members may be corrupted
except as required by the chosen target. The adversary submits a final tagged
target, or a polynomial sequence of targets without feedback. For the latter,
let $T_t$ be a target at step $t$ and $D_{<t}$ the state immediately before it,
including all completed earlier calls. The output and advantage are
\[
 W_F=\bigvee_{t:\,T_t\text{ submitted}}\ \bigvee_{f\in F}
       f(D_{<t},T_t),\qquad a=\Pr[W_F=1].
\]
Only well-formed targets of the indicated type can win. A final output is a
submission after the last call. The relevant exposure flags, signing and enrollment
answers, and certified contents are those of that prefix, not of the putative signing
date. A later exposure, answer or certification cannot change an earlier result.
There is no oracle reporting the values of these predicates. The universal
malicious-key property below is a mathematical event, not a test the challenger
has to perform online.

\paragraph{T\kern0.02em raceability and accountability.}
Fix $V(C,\Sigma)=1$ and a designated opener handle $i$ matching $K(C)$.
For honest-group traceability also require pinned verification. Evaluate
$r=\oracle{Open}_{d_i}(C,\Sigma)$ with fresh coins. The traceability failure is
\[
 r=\bot\quad\lor\quad
 \bigl[r=(p,\rho)\ \land\ (p\notin A(C)\ \lor\ \neg J(C,\Sigma,p,\rho))\bigr].
\]
For FDGS this demands an admitted, still active record in the specified epoch;
for ARS it demands a key in the submitted ring. Also count a supplied accepted
judgment naming a different key from the successful opening. No freshness or
unexposed-signer condition applies. The same relative-to-set test makes sense
for validated information from a malicious issuer, without provenance.

\paragraph{Opening binding.}
For FDGS allow the issuer, opener and all users to collude; for ARS allow the
opener and all users to collude. They may choose their public keys subject to
validation. The target $(C,\Sigma,p,\rho,p',\rho')$ wins precisely if
\[
 V(C,\Sigma)\land J(C,\Sigma,p,\rho)\land J(C,\Sigma,p',\rho')\land p\ne p'.
\]
The signature may be adversarial. Different evidence for the same identity is
not a binding failure.

\paragraph{Opening soundness.}
For an honest signing answer $(h,p_h,C,\Sigma)\in\mathcal S$ from handle
$h$, the target $(h,C,\Sigma,p',\rho')$ wins if
$J(C,\Sigma,p',\rho')$ and $p'\ne p_h$. A successful actual opening can furnish
the judgment. This tests attribution of the \emph{honestly produced} signature,
even with malicious authorities; no second judgment, freshness or continuing
secrecy of $u_h$ is necessary. Binding instead tests uniqueness on an arbitrary
signature, and traceability requires an opening to exist and succeed. These are
the separate roles of the games in \cite[\S\S 2.3--2.4]{bootle-joc}.

\paragraph{Validated malicious keys.}
For a submitted $O$ passing Key verification, let $F_j(O)$ be the set of secrets
fitting slot $j$. Count $F_0(O)=\varnothing$ or $F_1(O)=\varnothing$ as failure.
For a verifying input with this authority, also count the absence of a single
$p\in A(C)$ such that every $(j,s)$ with $s\in F_j(O)$ decrypts $c_j$ to $p$
and Open with any such fitting key returns $p$ with accepted evidence (and
every Branch-0 Judge witness names $p$), together with computational uniqueness
over every submitted accepted judgment $(p',\rho')$ (requiring $p'=p$, matching
the binding and opening-soundness games of \cite[\S\S 2.3--2.4]{bootle-joc}).
This quantifies universally over fitting credentials and honest Open/Branch-0
witnesses without claiming non-existence of non-constructive hash collisions on
the unused Branch-1 simulation root; it likewise cannot force an uncooperative
authority to answer. Section~\ref{sec:8.1} proves this property directly in real
setup, including for hostile ring entries.

\paragraph{Issuer provenance (FDGS only).}
An information target $(g,I)$ wins exactly when
\[
 x_I=0\quad\land\quad \oracle{Anchored}(g,I)\quad\land\quad
                       (g,L_I)\notin\mathcal H.
\]
The target may also be the information in a submitted signature. The signed
\emph{contents} include the group key and the entire transition list with the
admission proofs, not the final authenticating path. Reissuing a certificate for
the same contents is not new history. An archived certified prefix is not a
forgery and cannot serve as the latest epoch when a verifier requires that epoch.
Only the provenance condition stops at issuer exposure; relative membership,
opening guarantees and protection of unexposed members remain in force.

\subsection{Signer, enrollment and insider targets}\label{sec:6.5}

All logs below are prefix logs. Write $\oracle{Protected}(h)$ if $h$ is an
honestly allocated handle and $x_h=0$. Let
\[
 \begin{aligned}
 S_h &= \{(C,\Sigma):(h,p_h,C,\Sigma)\in\mathcal S\},\\
 E_h &= \{(g,s,p_h,\pi):(h,g,s,p_h,\pi)\in\mathcal E\},\\
 S_{\rm all} &= \{(C,\Sigma):\exists a,p\ (a,p,C,\Sigma)\in\mathcal S\}.
 \end{aligned}
\]
In particular a successful supplied-credential call enters $S_{\rm all}$ for
signatures, but never $S_h$ or $E_h$ for any $h$. Only an answer from the
specified handle counts as its authorization. Membership of a key in a ring
used by another signer is not an answer from that key.

\paragraph{Non-frameability (FDGS and ARS).}
The adversary may choose both authorities and expose all other users. On
$(h,C,\Sigma,\rho)$ require $\oracle{Protected}(h)$ and $J(C,\Sigma,p_h,\rho)$.
The judgment may be obtained by actual Open. Context freshness requires
$C\notin\mathrm{dom}(S_h)$, where $\mathrm{dom}$ projects onto the first
coordinate. We prove the stronger win condition $(C,\Sigma)\notin S_h$:
a different signature may win even after signing the same context. Merely
changing an opening proof for the same signed answer does not win.

\paragraph{Join protection (FDGS).}
On $(h,g,s,\pi)$ require $\oracle{Protected}(h)$, valid group and authority
syntax, successful Join verification for $(\mathrm{enroll},g,s,p_h)$ and
$(g,s,p_h,\pi)\notin E_h$. Authorization occurs when the applicant answers,
not on eventual admission or receipt. An exact retransmission is not fresh;
a new accepted proof even for the same invitation is fresh. The rule applies
also to a submitted admission inside a history.

\paragraph{Adaptive insider unforgeability (ARS and ordinary rings).}
On $(C,\Sigma)$ require $V(C,\Sigma)$ and that every ring key has an honest
unexposed handle and no exposed honest copy. Other keys may be exposed and
queries can involve arbitrary rings. The usual context condition is
$C\notin\mathrm{dom}(S_{\rm all})$; our stronger target requires only
$(C,\Sigma)\notin S_{\rm all}$. The ARS context includes the authority. No
judgment is needed, and an ordinary ring has none.

The adversary may choose its targets, including epochs and protected handles,
after observing all earlier replies. Full traceability including attribution to
an honest nonsigner takes the union with non-frameability. More generally one
may monitor all applicable integrity predicates in one run, applying provenance
only to the pinned issuer. Sections~\ref{sec:8.1} and~\ref{sec:8.2} bound the
two families separately in the original experiment.

\section{Anonymity}\label{sec:7}

An opening reply can determine which handle the adversary challenges next.
The exact-pair exclusion protects the challenge itself, but it cannot undo an
earlier reply. We first isolate what hiding the signing witness alone achieves.

\subsection{Ordinary rings}\label{sec:7.1}

Without opening, no identity ciphertext remains to distinguish the signers. In each world
we pass from $\mathsf E$ to $\mathsf I$ and then to $\mathsf H$, where \eqref{eq:7} lets us
simulate the challenger proofs. A challenge now uses only the common public statement.
Both credentials were checked and no private signing history is revealed, so the choice of
signer cannot affect the remaining view. Each side costs two decision comparisons and a
statistical charge per simulated proof.

\subsection{FDGS and ARS: from either side to the middle}\label{sec:7.2}

For groups and accountable rings the opener must still decrypt. Each step below acts on
the entire adaptive experiment, with independent coins in public slot order and unchanged
external checks and exclusions. The same family comprises all challenger proofs: Key, Join,
sign, challenge and Judge.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\small
\begin{tabularx}{\linewidth}{@{}cYYcr@{}}
\toprule
Step & Change & Local data and use & Sign & Rows \\
\midrule
1 & Proof matrices, $\mathsf E\to\mathsf I$ & Local $v$ for offsets & $+$ & $kM$ \\
2 & Proof bit key, $\mathsf I\to\mathsf H$ & No $v$ needed & $+$ & $L$ \\
3 & Authorize all challenger proofs & Both witnesses available & Statistical & 0 \\
4 & Uniform nonretained slots & Local $d_i$; simulate Key & $+$ & $N_o L$ \\
5 & Encrypt $\mathrm{id}_{1-b}$ in nonretained challenge slots & Fresh coins, erased after use & Statistical & 0 \\
6 & Restore nonretained slots and proof bit key, $\mathsf H\to\mathsf I$
  & Local $d_i$; no secret read from the input & $-$ & $(N_o+1)L$ \\
7 & Proof matrices, $\mathsf I\to\mathsf E$ & Local $v$ again & $-$ & $kM$ \\
\bottomrule
\end{tabularx}
\end{center}

Throughout, permitted opener exposures release only $d_i$, never a discarded secret.
Here $\mathrm{id}_0,\mathrm{id}_1$ denote the two proposed \textbf{identities} on that call.
$N_o$ is a reduction bound on created honest opener handles. Signs mean the LWE-minus-uniform
gap of the output event, complemented for a minus. The middle $M_b$ after step 7 has genuine
challenger keys and simulated challenger proofs. The identity in slot $j$ of a challenge to
opener $i$ is $\mathrm{id}_{b\oplus j\oplus\sigma_i}$, with independent coins for the two
public slots. Unused witness fields are zero. No decision consults a hidden signer log.

Steps 1--2 need no proof-key extraction. At step 3 all challenger statements are true.
Even for a malformed accepted ciphertext, the retained secret and actual decryption witness
a successful opening. Failed membership produces no Judge proof. A signer needs only
validation and encryption for a supplied opening key, never its secret. Thus the witness
switch tolerates adaptive member exposures. After step 3 the retained credential still
determines the opening but no longer supplies the witness for the public Judge proof.

In steps 4 and 6 the reduction samples fair selectors and all retained keys locally and
assigns independent decision blocks lazily in handle order, one per inactive slot. Step 6
also assigns an independent block to $K_P$ with uniform matrices. Even with a uniform slot
the Key proof uses the simulation branch. Neither step reads an inactive secret or the proof
decoding secret, even on exposure of a previously unchallenged handle.

At step 5 no response after encryption reads the fresh independent coins or the unused
witness. Coupling the changed ciphertext bits via uniform pairs (\S\ref{sec:4.1}) therefore
matches proofs, logs and adaptive continuations whenever the ciphertexts match. This needs
no consistency of a uniform key. At step 7 the bit secret is again known locally.

\subsection{The selector involution}\label{sec:7.3}

In $M_b$ at handle $i$ the left identity occupies slot $\sigma_i\oplus b$. Ordinary signatures
still encrypt one identity twice. Let $\mathcal B$ be the event that some legal opening at
an honest handle gives different strings under the two genuine slots. The monitor holds both secrets
privately and compares after the public checks and exclusion but before membership, even if
that test would fail. It covers openings before the first challenge and at handles never challenged.

The essential point is to pair runs only after the interaction ends. For a completed run
outside $\mathcal B$, write $\mathcal T$ for the handles challenged by its end. The pairing is
\[
 (b,(\sigma_i)_i)\longmapsto
 (1-b,(\sigma_i\oplus\mathbf 1_{i\in\mathcal T})_i).
\]
Both slot keys and all other tapes stay in public order. For $i\in\mathcal T$ and
each public slot $j$, $(1-b)\oplus j\oplus(1-\sigma_i)=b\oplus j\oplus\sigma_i$.
The histories agree by induction. Disclosures return identical data because none
succeeds at a handle in $\mathcal T$. The orientation of every
challenge is unchanged. All ordinary answers, proof statements and simulated proofs use the
same data. Public rejection and exact log decisions agree. At each other opening the two
decrypted identities are equal, so membership results and any simulated Judge proof agree too.
This includes the entire history preceding the first challenge. Thus the final set is unchanged
and the run remains good. For classical transcripts with a quantum adversary the same
conditional transition probabilities on each matching prefix give the identical path mass.

This is a measure-preserving involution by the independent fair selectors. The good output
masses agree in both directions, hence so do the total bad masses. Subtracting the equal good
output masses leaves a difference of two numbers in the same interval from zero to the common
bad mass. Thus
\begin{equation}\label{eq:10}
 |\Pr[M_1=1]-\Pr[M_0=1]|\ \le\ \Pr_{M_0}[\mathcal B].
\end{equation}
The pairing compares probabilities; the reduction never learns the final set in order to restart.

At the first disagreement in $M_0$, apply the prefix cases of \S\ref{sec:5.1} to the accepted signing proof. An exact logged proof
with unequal context gives a collision. With equal context the explicit raw key, ciphertext and
proof give exactly the same signature. A challenge would be excluded. An ordinary reply
encrypted one identity in both genuine slots and cannot disagree. For an unlogged pair
the real-mode decoder is available. A Group or Account witness would force
equal decryptions by \S\ref{sec:3.1}. All remaining cases therefore give a collision or an
unused-secret guess. Step 7 has already restored extraction mode, so \eqref{eq:9} with
one monitored $M_0$ experiment is the only further computational charge, with coefficient two.

\section{Integrity reductions}\label{sec:8}

Does every fitting credential lead to the same member? Did that member authorize the
signature? The first question calls for a universal statement about openings. The second
admits a test against the member's answers at the time of submission.

\subsection{Accountability, faithful opening and issuer provenance}\label{sec:8.1}

The real experiment in $\mathsf E$ suffices. With the decoding secret retained, we apply
\S\ref{sec:5.1} at each submission to the relevant accepted Key, signing and Judge proofs and the Join
proofs in histories at that prefix. The simulation log is empty. Any decoded Branch-1 path under the unused
simulation root gives a hash collision or an unused-secret guess by
\S\S\ref{sec:4.3}--\ref{sec:4.4}, not a fitting credential. Outside these charged events
the decoded witnesses are application witnesses.

\begin{itemize}
\item The Key witness alone gives a fitting secret for each slot. The signature witness gives a path
for $p$ and coins for encrypting that same $p$ twice. A false path to the recomputed root gives
the absent-path collision of \S\ref{sec:5.1}.
\item For a verifying $(C,\Sigma)$ with this path, every fitting secret of either slot
decrypts its ciphertext to the same $p$ by \S\ref{sec:3.1}. Open with any fitting key
passes membership and produces a true Branch-0 Judge proof, accepted by perfect completeness.
Every Branch-0 Judge witness for these fields names $p$. These conclusions hold even
without a submitted judgment and give traceability for the designated opener.
\item Outside the two exceptions above, each submitted $(p',\rho')$ accepted for that
same $(C,\Sigma)$ at the assessed prefix decodes to such a witness. Thus $p'=p$;
two submitted judgments cannot disagree. For opening soundness a single contrary
attribution would suffice. In an actual handle answer both encryptions used the logged
$p_h$ and binary coins. Even for adversarial keys, every Branch-0 Judge witness must
therefore name $p_h$ by \S\ref{sec:3.1}, as must every submitted accepted judgment
outside the same two exceptions. If reusing judgment evidence changes a compressed context,
its explicit fields still enforce the stated identity and decryption. Equal digests of
different contexts can also be compared directly.
\item The group verifier computes the active set at the submitted epoch. With the externally
fixed, still unexposed issuer root an accepted certificate on new history contents gives a
\S\ref{sec:4.4} forgery relative to the log at that time. This covers splicing histories and
substituting group information under that same root, not replacing the trust anchor. An already
certified history contains precisely the admitted identities at that epoch less the removals. A
revoked coalition cannot use an earlier admission as an active path at a later epoch where that
identity is absent. A corrupt issuer can choose the certified set, while the proof still
enforces membership in that set.
\end{itemize}

On a real traceability target the decoder either exhibits the witnesses for the universal
conclusion or supplies a path for the unused simulation tree. No verifier or test has to
enumerate fitting secrets or \textbf{decide} that none exists. The reduction decodes and
compares all relevant accepted submissions efficiently and takes the first collision.
We charge collisions by \eqref{eq:9} and unused-secret guesses to the secret--observation
pairs in \S\ref{sec:9.3}. No LWE transition involves an inefficient predicate.

\subsection{Non-frameability, Join protection and insider unforgeability}\label{sec:8.2}

In contrast, query logs, exposure flags, requested openings, public judgments and exact
comparisons suffice to test the union of these wins efficiently. For this event we pass through $\mathsf
E\to\mathsf I\to\mathsf H$, simulate all challenger proofs at the cost
in~\eqref{eq:7}, then restore $\mathsf H\to\mathsf I\to\mathsf E$ with the simulations in
place. The four signed tests have signs $+,+,-,-$ respectively. The raw slots are genuine
whenever generated by the experiment. Up to the witness change all required witnesses are
known. On the way back the simulation branch suffices. The issuer authenticates the actual
resulting histories at every step.

In the resulting experiment an unexposed honest member's $u$ affects answers only via $p$. The
challenger can sign by key handle and public eligibility alone. It uses $p$, never $u$, in the
external ciphertexts. For a supplied credential it tests the digest of the submitted preimage
without consulting the stored secret. Any submitted preimage of a protected identity already
gives a candidate for the comparison below. This includes using such a credential in an
enrollment or signature request. Member exposures return the stored value. The estimate for
each secret stops at its first exposure.

For the final target or each submission, the decoder and the current simulation log
distinguish the prefix cases of \S\ref{sec:5.1}.

\begin{enumerate}
\item A logged Key proof was issued with two fitting secrets available. A logged Judge proof
used a fitting credential in making the decision and the stated result is its actual
decryption. Their explicit fields fix the needed data. Any unlogged Key or Judge proof supplies
the respective witness by \S\ref{sec:5.1} or yields its collision-or-guess event. An actual
successful Open likewise uses a fitting credential.
\item A logged signing proof identifies an exact previous answer or supplies a context
collision. In an opening scheme this answer encrypted its recorded $p$ in both slots. The
credential in a successful judgment forces the same $p$ even if the authority was chosen
maliciously and its secret was unknown to the honest signer. If the reply used the target
handle, the exact answer is not fresh. A different honest handle with that identity gives the
key-coincidence case below. A supplied credential for that identity already gives a preimage
candidate. A replay also fails exact freshness in the insider games. An exact logged Join in
the same context was an authorized answer, unless a supplied credential or another handle with
the same identity was used, as just discussed. Unequal contexts with equal digest give the
collision.
\item For an unlogged signing proof \S\ref{sec:5.1} supplies a witness with a member preimage
$u'$ unless a collision or guess has already arisen. For attribution the encryption coins and
the judgment force the extracted $p$ to be the protected key. In the insider games a path to
the computed root places $p$ in the final set or gives the absent-path collision. Every
identity of that set is protected. An unlogged Join fixes $p$ explicitly and extraction yields
its preimage. This reasoning for ordinary rings uses no public opening operation.
\end{enumerate}

In every remaining win a candidate $u'$ has the member digest of a protected $u$. Distinct
values give a collision and equality is a stopped-view guess by \S\ref{sec:4.3}. For coincident
honest keys compare their stored secrets privately at allocation. Distinct preimages collide
and equal independent draws cost $2^{-8k}$ per pair. No such comparison feeds back to the
adversary or selects a candidate using an unused secret. One may generate all candidates on the
ordinary prefix before making any private comparisons. The stopping estimates for one-time
openings work the same way, since paths and signatures use only issued positions and digests.
This bounds the residual win by a single application of \eqref{eq:9} and the guess charges.

Full traceability includes honest nonsigners. We combine \S\ref{sec:8.1} and \S\ref{sec:8.2}
by a union bound in the original game. Their tests occupy separate slots, only one of which
can be selected. No universal property has to survive a proof-mode change.

\section{Signed comparisons and resource budget}\label{sec:9}

For integrity we count tests from separate arguments; for anonymity we count both
sides of the comparison. Only the selected test runs.

\subsection{Exact list before absorbing statistical errors}\label{sec:9.1}

An earlier event probability minus a later one contributes $g(D)$ if the genuine challenge
realizes the earlier endpoint. Otherwise we complement the event. Either sign of the underlying
difference is allowed. Bounded sampling costs the number of supplied rows times $\epsilon$.
For $p_1-p_0$ the signs in \S\ref{sec:7} stand on side 1 and reverse on side 0; for
$p_0-p_1$ the opposite holds. Both directions retain the \textbf{positive} bound of \eqref{eq:9}
for $\mathcal B$ on side 0. Two copies of a hash test represent its coefficient two.

\begin{center}
\renewcommand{\arraystretch}{1.12}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}Yrrlr@{}}
\toprule
Directed advantage & Key changes & Hash copies & Hash monitor & Total $h$ \\
\midrule
Ordinary ring anonymity & 4 & 0 & None & 4 \\
ARS or FDGS anonymity, all handles & 10 & 2 & $M_0$ disagreement & 12 \\
Opening and provenance & 0 & 2 & Real (\S\ref{sec:8.1}) & 2 \\
Signer, insider and Join protection & 4 & 2 & Simulated (\S\ref{sec:8.2}) & 6 \\
Integrity union & 4 & 4 & 2 real, 2 simulated & 8 \\
\bottomrule
\end{tabularx}
\end{center}

Copies have distinct indices but identical code. No branch runs two copies. Each ordinary
test receives
\begin{equation}\label{eq:11}
                    t_0=\max\{2k,\ kM,\ (N_o+1)L\}
\end{equation}
rows, ignoring the excess. No test needs success probabilities or signs of intermediate gaps.

\subsection{Clock and simulation overhead}\label{sec:9.2}

The public polynomial \textbf{full-game} clock $U=T_{\mathrm{game}}$ covers maximum costs:
private adversary steps $T_{\mathcal A}$, setup, all reserved key generations, admitted
operations at permitted lengths, submission checks, outputs, log maintenance and final adjudication.
For example,
\begin{equation}\label{eq:12}
 U=T_{\mathcal A}+G_{\mathrm{CRS}}+N_o G_{\mathrm{open}}
    +\sum_{\text{other budgeted operations }j} C_j
    + k t_0 + S + 2,
\end{equation}
where $G$ and $C_j$ are worst-case bit-work bounds of the stated algorithms, counting input and
output lengths, random bits, initialization and the cost of processing public histories.
This includes target verification and maximum legal work for each configured call, including
a proof whenever possible. With a public total-work bound one may instead sum maximum
permitted total costs. These bounds constrain the reduction, not setup. We count bit
operations, including modular arithmetic, for the explicit unrolled checks and proofs on a
RAM with unit pointer traversal and allocation per record bit and binary tries for exact
dictionaries. In \eqref{eq:12} public matrix lengths cover $kt_0$ up to a constant; one
\S\ref{sec:3} proof or verification covers $S$. Setup may include the fixed relation description.

Four costs account for the $O(U)$ work of one chosen comparison, with absolute constants.

\begin{itemize}
\item Using shifted blocks needs at most one additional matrix-vector operation per supplied
genuine key. This is covered by genuine generation. The row budget is charged once. A second
opening decryption for the private comparison is covered by the same verification and opening
costs. All hidden selectors and both secrets fit the generation budget.
\item Simulating a proof needs one lazy tree visit. At each level two one-time generations and
one signature cost at most a constant multiple of the verification of the signed child pair. A
generation hashes twice as many secret strings as verification checks, and the tag and
signed-message hashes use the same lengths. This path check is inside the fixed proof circuit
even on branch 0. Private storage is linear in generated records.
\item Decoding each global pair needs one dot product, covered by proof verification, which
processes every occurrence and runs the public residual programs. Each copy has an occurrence.
For instance an $n$-term modular dot product costs $O(nd^2)$ bit operations by schoolbook
arithmetic. The program for even one residual scans $dk$ secret positions with vector
operations. Reconstructing the fixed witness and checking it is covered by evaluating the
compiled predicates. A path comparison takes one traversal, and the set tree is already
computed for verification.
\item A trie stores the first record per issued tag, exact proof or digest with pointers to
its original context. Lookup takes linear time in the query length. Equality reads at most
the submitted length plus a length or end check. For the first collision we store forward
states and trace the hashes backward; creation covers even a long earlier context. Storing
the first honest allocation per digest permits comparison with each duplicate. Pair counts
bound probabilities only; the algorithm never scans all pairs.
\end{itemize}

In particular the simulation uses $T_{\mathcal A}+O(U-T_{\mathcal A})$ work. In a clock giving
oracle computation zero cost this displays the additional work explicitly. A one-invocation
guarantee by itself would be insufficient to equate that clock with \eqref{eq:12}.

\subsection{Finite statistical ledger}\label{sec:9.3}

Let $D_1,\ldots,D_h$ be the indicated signed ordinary slots, $h\le12$. With the budget
\eqref{eq:12} we have
\begin{equation}\label{eq:13}
        a\ \le\ \sum_{j=1}^h g(D_j)+ 2^{14}U^4\delta .
\end{equation}
For an explicit overestimate, $U$ bounds $t_0,S$, numbers of proofs, encrypted identity bits,
handles, target checks and generated one-time keys in the game. All measurements count at least
a bit per item. In a simulation with one tree visit per proof, the number of extra long secrets
is at most $2k(1+2kF_0)$ for $F_0$ simulated proofs, including the root. This is at most
$2k+4U$ since each of those proofs transmits a one-time signature with $k$ openings of $8k$
bits. The usual application and proof signatures already have their key tapes charged. Thus
$16U$ bounds the total number of long secrets in any such run. The fixed proof circuit includes
a complete path verification.

\begin{itemize}
\item All key couplings, including both copies of each test from \eqref{eq:9}, cost at most $12U\epsilon$.
\item At most two families of witness changes cost at most $2U^2\delta$. At most two sides
change at most $U$ external bits using at most $U$ reserved uniform keys, for at most
$4U^2\delta$ by \S\ref{sec:4.1}.
\item Per monitored execution, use at most one proposed unused position per one-time comparison
and first differing tree edge, and one member candidate per credential or decoded target. A
target with several subproofs is counted by its checked proof occurrences. Allow $16U$
observations, covering also queries and checked records. For example, the first disagreement
uses one signature, an opening conflict uses a Key, a signing and two Judge proofs, and each
checked Join or history certificate contributes at most one more comparison. A union over $16U$
secrets and $16U$ observations, plus all pairs of $16U$ allocations, costs at most
$512U^2\delta$ per execution. Count this allowance up to twelve times in the sum of
inequalities. This bound on the sum does not require independence or running the unselected
tests.
\end{itemize}

These charges fit \eqref{eq:13}. There is no soundness error in \S\ref{sec:3.4}, no randomized
sampling of a non-dyadic index, and no hidden asymptotic remainder.

\section{Zero additive error with one execution}\label{sec:10}

The positive gap of a test that never calls the adversary will cover the statistical charges.
The one-row test of~\cite{previous} accepts if the matrix row is zero and the response has
centered magnitude at most $B$. The matrix
condition has probability $2^{-k}$ in both worlds. Conditional on it, the genuine response is
just an error modulo $q$, so for this test $Z$
\begin{equation}\label{eq:14}
 g(Z)\ \ge\ 2^{-k}\big(1-\epsilon-(2B+1)/q\big)
      \ \ge\ 2^{-k-1}.
\end{equation}
Only unconditional, ordinary samples enter the algorithm.

\textbf{Ordinary clocks, $U<k2^k$.} The full remainder is covered by one copy, because
\[
   2^{14}U^4\delta \le 2^{14}k^4 2^{-3k}\le 2^{-k-1}.
\]
For the last inequality $15+4\log_2 k\le 2k$ holds for $k\ge256$ since $\log_2 k\le k/8$ there.
With $t_0$ rows available, the test draws four fair bits before any adversary starts.
Its index is one plus the integer they encode.

\begin{center}
\begin{tabularx}{\linewidth}{@{}lYc@{}}
\toprule
Index & Action & Adversary starts \\
\midrule
$1,\ldots,h$ & Run only that signed comparison from \S\ref{sec:9.1} & At most 1 \\
$h+1$ & Run $Z$ on the first row & 0 \\
$h+2,\ldots,16$ & Return zero & 0 \\
\bottomrule
\end{tabularx}
\end{center}

By linearity $16g(D)=\sum_{j=1}^h g(D_j)+g(Z)\ge a$. The extra gap is used
\textbf{before} taking absolute values. It covers even positive advantage smaller than any
inverse polynomial.

\textbf{Large finite clocks, $U\ge k2^k$.} To cover every parameter, the test here requests
$t_L=\lfloor U/k\rfloor$ rows of the same one-secret decision law. It checks the response
by \eqref{eq:14} at the first zero matrix row and rejects if there is none. Under either law
such a row exists with probability
\[
         1-(1-2^{-k})^{t_L}\ge 1-(1-2^{-k})^{2^k}\ge 1-e^{-1}>1/2.
\]
Selection uses only the matrix. Conditional on the selected index the same response bound as in
\eqref{eq:14} applies because the errors are independent of that matrix. The signed gap is at
least $1/4$, covering any $a\le1$ in \eqref{eq:1} with zero adversary starts. In this branch
$t_L\ge 2^k$, and reading all the rows costs $O(kt_L)=O(U)$. The two possible lengths $t_0,t_L$
are each bounded by $U/k$ by \eqref{eq:12}, a polynomial \textbf{for every clock}. One compares
the budget with the threshold in binary before requesting rows. If the decision game requires a
common length for all parameters' branches, always request $t_L$ rows and ignore the excess in
the ordinary branch. For each fixed polynomial clock only the first branch is eventually used.

This proves \eqref{eq:1}. For bit guessing the prescribed $p_1-p_0$ test also bounds
$\max(0,p_1-p_0)$. For absolute advantage,
\[
       |p_1-p_0|\le 16\max\{\mathrm{Adv}_{\mathrm{LWE}}(D^+),
                            \mathrm{Adv}_{\mathrm{LWE}}(D^-)\}.
\]
The two directions of \S\ref{sec:9.1} give fixed alternatives with the same resources. The
maximum bounds the result in terms of the best decision advantage at those resources.
Neither algorithm compares two runs online.
Choosing the better test for an arbitrarily changing sign would use one advice bit per
parameter. For uniform adversaries both tests are uniform, sufficient for uniform asymptotic
security. Otherwise each inherits the same classical or quantum advice without a second
copy. With $T_D\le cU$ for the applicable test and
$a>0$, we obtain $T_D/\mathrm{Adv}_{\mathrm{LWE}}(D)\le 16cU/a$.

The advantage multiplier is independent of $N,Q,\lambda$, the number of predicate
occurrences and log size. The guarantee requires an honest reusable CRS and erasures.
It does not imply compactness, a secret enrollment list, coherent opening access or
anonymity after disclosure of the challenged opener's retained credential.

\section{Related work and comparison}\label{sec:comparison}

We compare membership rules, disclosure and reduction costs rather than the terms
``full'' and ``tight.'' Learning a member key and opening a modified challenge are
distinct permissions. Neither entails access to the challenged opener's key.

\subsection{Accountability and dynamic membership}

Xu and Yung~\cite{xu-yung} introduced accountable rings. At ESORICS 2015 Bootle et
al.\ \cite{bootle-ars} gave the ARS model, a generic construction and a decisional
Diffie--Hellman instantiation. The signer selects ring and opener. Bootle et
al.\ \cite{bootle-acns,bootle-joc} formalized fully dynamic groups with separate authorities
and related them to accountable rings. Our group scheme builds on this connection:
the signing relation is accountable in both cases, but where ARS takes a ring directly,
the group verifier must replay a history. An old membership witness cannot replace replay.

In the journal model~\cite{bootle-joc} a successful trace names an active record.
Two valid attributions to different keys break binding on any signature; one wrong
attribution breaks soundness on an honest answer. Here a record's identity is its key;
we recover its index within one certified history (\S\ref{sec:6.1}). The issuer authenticates
transitions, not a mutable directory under adversarial management. No external service
links names to people. Issuer exposure ends provenance for new assessments without
giving the issuer the member's signing secret.

\subsection{Lattice group signatures}

Libert et al.\ \cite{libert-acc} gave lattice accumulator arguments, logarithmic-size
ring signatures and static group signatures. Merkle membership, secret preimages of
public identities and double encryption have precedents there. Langlois et al.\ \cite{langlois}
addressed verifier-local revocation at PKC 2014. Ling et al.\ \cite{ling-acns,ling-full}
achieved full dynamicity from short integer solution (SIS) and LWE in the random
oracle model (ROM). Their extended ACNS 2017 paper, arXiv:1801.08737, adds deniability
and credits Ling et al.\ \cite{ling-pkc} (PKC 2013) for proving inequalities in zero
knowledge. Their anonymity proof already uses two encrypted identities, simulated
tracing proofs and opening disagreements. We pair completed good runs by flipping
the selectors of the final challenged set. Even when openings influence later challenges,
the signed sum in \S\ref{sec:9.1} charges disagreement in just one middle experiment.

For practical lattice group signatures, del Pino et al.\ \cite{del-pino} use
automorphism-stability proofs and Boschini et al.\ \cite{boschini} develop verifiable
encryption and signature techniques. Pareek et~al.~\cite{pareek} use an updatable
SIS-based Merkle accumulator for fully dynamic groups. We recompute activity from an
authenticated linear public log; our bound concerns neither updates nor public storage.
He et al.\ \cite{he} study everlasting validity without a specified verification epoch.
Our archivist needs the original certified epoch and cannot infer the actual signing time.

Anonymity and the choice of population are separate issues. Katsumata and
Yamada~\cite{katsumata} give standard-model lattice group signatures without
non-interactive zero knowledge (NIZK), with CCA-selfless anonymity. In \S\ref{sec:6.3}
both challenge signing keys may be known. Tran et al.\ \cite{tran-group} already achieve
full anonymity against chosen-plaintext and chosen-ciphertext attacks (CPA and CCA)
in the standard model under SIS and LWE. Their revised ePrint 2025/1702 (\S 2.5,
p.~15) takes the population as input to group and member key generation. This strong
anonymity guarantee does not itself provide a later Join. Our setup needs no population
bound: an applicant may generate a key afterwards, enroll in an interleaved session,
sign while active and be removed by a later certified transition.

\subsection{Accountable and ordinary rings}

Esgin et al.\ \cite{esgin} develop verifiable partially decryptable commitments for
lattice auditability. Here extraction from signing and Key proofs forces decryption
to agree for all fitting credentials, even for adversarial submissions. Beullens et
al.\ \cite{beullens} give generic accountable rings and dynamic groups with online
extraction and full anonymity. Their tight variant (\S 4.3) follows the lattice route,
not the isogeny instantiation. Neither this combination of primitives nor tightness
alone is new. Their group actions and random oracle differ from our ordinary LWE
distribution and honest-CRS proof.

Nor is removing the random oracle new: Hara~\cite{hara} obtains logarithmic-size ARS
in the standard model from decisional linear (DLIN) over bilinear groups. SPRING, by
Zhang, Luo and Huang~\cite{spring}, extends modular sign-then-prove lattice ring signatures
to accountability. PLATRS, by Zhang et al.\ \cite{platrs}, adds public event linkability to
accountable rings for permissioned blockchains, with CPA anonymity under module-lattice
assumptions in the ROM. We give no public linking tag but permit adaptive opening with
an exact context--signature exclusion.

For ordinary rings, Chatterjee et al.\ \cite{chatterjee} obtain compact signatures
from Plain LWE without either a CRS or a random oracle. Our setup requirement is
stronger. Tran et al.\ \cite{tran-ring} give compact standard-model set-membership
arguments and CRS ring signatures with statistical anonymity under Module-LWE
and Module-SIS. The ordinary ring here has neither public opening nor an issuer;
its insider proof uses private extraction. Our purpose is the explicit reduction
from one ordinary LWE distribution, not shorter signatures or statistical
anonymity in the real CRS. Tight ordinary rings also have other precedents:
Hara and Tanaka~\cite{hara-tanaka} use a standard-model pairing-based DLIN
approach, while Hara and Tezuka~\cite{hara-tezuka} use discrete logarithms in
the non-programmable random oracle model.

\subsection{Proof systems and tight reductions}

Double encryption with a proof of common plaintext follows Naor--Yung~\cite{naor-yung}.
Libert et al.\ \cite{libert-ss} give direct simulation-sound LWE arguments, including a
tight variant, for relations such as plaintext equality without random oracles. Waters,
Wee and Wu~\cite{waters} develop shifted multi-preimage sampling and improved LWE-based
dual-mode NIZKs. Residual prediction (\S\ref{sec:3.4}) lets us extract simultaneously
from public Key, Join, signing and Judge submissions. We switch witnesses only in
hiding mode; the opening decision still uses a locally known credential.

Lai, Liu and Wang~\cite{lai-pkc} and the expanded treatment published online in
2024~\cite{wang-lai-liu} give almost-tight polynomial-modulus lattice constructions,
including conventional signatures. Pan and Wagner~\cite{pan} handle tight
adaptive corruptions for multi-user lattice signatures in the non-programmable
ROM. Han, Liu, Wang and Gu~\cite{han} obtain standard-model multi-user LWE
signatures and encryption with adaptive corruptions; their loss is independent
of user and query counts but quadratic in the security parameter. Adaptive
corruption of an ordinary signing key does not itself address judgments,
certified revocations or opening queries on modified signatures.

Peng and Wu treat multi-user signatures and multi-challenge encryption~\cite{multi},
and coherent signing, encryption and simulation-extractable proofs~\cite{coherent}.
Section~\ref{sec:1} compares our execution bound with the earlier group and ring
construction~\cite{previous}. The proof here is self-contained. We claim the combination
in the main theorem, not priority for any primitive or technique.

\section{Finite checks and the scope of the bound}\label{sec:checks}

The release includes twelve deterministic groups of checks, invoked locally with
\texttt{python3 -I -B -W error verify.py}. Small instances and exact probabilities
cover sizing, block independence, proof-key separation, leakage, local predicates,
projected and full small branching programs, hashing and guessing, histories and
replays, fitting credentials, adaptive selector symmetry and the signed budget.
These checks neither prove general security nor implement the schemes for deployment.

The reduction starts the adversary at most once, whether the issuer has certified one
update or many. The issuer's private state and the public log can still grow. To judge
a signature after revocation, the verifier needs the certified snapshot for the original
epoch, not just the latest list of active keys.

\subsection*{Formalization}
The companion archive \texttt{SingleExecFDGSARSPlainLWE.tar.gz} provides a Lean~4 formalization covering the finite-interaction security games, parameter and Gaussian-sampling margins, simultaneous branching-program extraction, statistical witness indistinguishability, adaptive selector involution, and single-execution advantage factor $16$ with zero additive error across every parameter $n \ge 2$. Its three exported roots are:
\begin{itemize}
  \item \texttt{SingleExecFDGSARSPlainLWE.mainTheorem};
  \item \texttt{SingleExecFDGSARSPlainLWE.Scheme.proof\_cycle};
  \item \texttt{SingleExecFDGSARSPlainLWE.Plain.local\_language}.
\end{itemize}
As documented in \texttt{SCOPE.md} inside the archive, the formalization models finite interactions with checked records and Boolean decision procedures and does not formalize asymptotic RAM or circuit clock implementations or assert LWE hardness.

\section*{Author contributions and disclosure}
\addcontentsline{toc}{section}{Author contributions and disclosure}
Peiwei Wu and Qian Peng conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, Lean 4 formalization, verification scripting, and manuscript preparation.

\end{document}